\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dd}{\mathrm d}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\hypersetup{pdftitle={A sharp moment criterion for the central limit theorem under maximal correlation mixing},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. A sharp moment criterion for the central limit theorem under maximal correlation mixing},pdfkeywords={maximal correlation, central limit theorem, moment conditions, Poisson clusters}}
\title{A sharp moment criterion for the central limit theorem under maximal correlation mixing}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Ibragimov proved a central limit theorem under summability of the maximal correlations at dyadic lags. When this sum diverges, Peligrad gave a sufficient moment condition and Matsui refined it for logarithmic rates. We prove a converse when the rate is specified up to a constant. Let $h(k)$ decrease to zero, suppose $B(x)=\sum_{1\le j\le\log_2 x}h(2^j)$ tends to infinity, and let $L\ge1$ be finite and nondecreasing. For centered strictly stationary sequences with finite variance and diverging partial-sum variance, $\rho(k)=O(h(k))$ and $\mathbb E X_0^2 L(|X_0|)<\infty$ guarantee the variance-normalized central limit theorem precisely when $\log L(x)/B(x)\to\infty$. Otherwise we construct a sequence for which every affine normalization fails to give a nondegenerate limit. If the lower limit of the ratio is zero, for each prescribed positive rate constant we can choose such an example. The construction joins finite random sets across random gaps. Deleting a single join bounds the correlation of arbitrary functions of the two observed fragments.
\end{abstract}


\section{Introduction}
When the dyadic series of maximal correlations diverges, how much extra integrability is needed to force a central limit theorem? The distinction between a specified bound and a rate up to a multiplicative constant matters even for logarithmic moments.

Let $\rho(k)$ be the supremum of absolute correlations between nonconstant square-integrable variables measurable through time zero and from time $k$ onward, respectively. For strictly stationary centered sequences with $\E X_0^2<\infty$ and $\sigma_n^2=\Var(\sum_{i=1}^n X_i)\to\infty$, consider a nonincreasing envelope $h(k)\downarrow0$.
Write $S_n=\sum_{i=1}^n X_i$. The central limit theorem (CLT) will always mean $S_n/\sigma_n\Rightarrow N(0,1)$. A universal assertion is one that holds for every sequence in the class. In $\rho=O(h)$ the constant may depend on the sequence.

\begin{theorem}[Weighted moment criterion]\label{main}
Suppose $B(x)=\sum_{1\le j\le\log_2 x}h(2^j)$ diverges. For any nondecreasing finite $L\ge1$, in the same class subject to $\rho(k)=O(h(k))$ and $\E X_0^2 L(|X_0|)<\infty$, the universal scalar CLT holds exactly when
\[
 \boxed{\qquad \log L(x)/B(x)\longrightarrow\infty.\qquad}
\]
A finite lower limit permits failure of every nondegenerate affine limit for some finite rate constant. A zero lower limit permits arbitrarily small constants.
\end{theorem}

For example, take $h(k)=(\log k)^{-p}$ for large $k$, $0<p<1$, and $L(x)=\exp((\log(2+x))^\beta)$ with $0<\beta<1$. Then $B(x)\asymp(\log x)^{1-p}$, so the condition is $\beta>1-p$. At $p=1$ use $L(x)=(\log(e+x))^u$, $u>0$. Now both logarithmic costs are of order $\log\log x$. Thus no fixed power $u$ suffices for the entire $O(h)$ class, although a sufficiently small rate constant does suffice for each $u$.

\begin{corollary}[A rate alone]
The universal variance-normalized scalar CLT under $\rho(k)\le h(k)$ holds exactly when
\[
 \boxed{\displaystyle\sum_{j\ge1}h(2^j)<\infty.}
\]
Sufficiency is due to Ibragimov \cite{ib}. If the series diverges, then for every $\delta>0$ there is a sequence in the stated class with $\rho(k)\le\delta h(k)$ at every lag for which no deterministic affine normalization has a nondegenerate full-sequence limit.
\end{corollary}

Taking $L=1$ in Theorem~\ref{main} gives the converse in the corollary. Bradley \cite{br80} constructed a stationary sequence with $\rho(k)\to0$ and diverging variance for which the normalized sums fail to be asymptotically normal. His 1980 example already gives partial attraction to nonstable laws. His later work \cite{br87,br02} examines quantitative counterexamples and information regularity. In particular the logarithmic-power examples are precedents for the converse, as explained in \cite[Remarks~2.4--2.5]{mat}. Partial attraction to a nonstable law is already an obstruction to a stable full limit. Here the nonsummable envelope can be prescribed at every lag, including at discontinuous drops.

The positive direction of Theorem~\ref{main} also follows from Peligrad's moment criterion \cite{pe87}, in the form recalled by Matsui \cite[Theorem~1.2]{mat}. Indeed, for every fixed rate multiplier the sum of $\rho(2^j)$ through $\log_2 n$ is $O(B(n))$. Monotonicity gives $B(n)\le2B(\sqrt n)+O(1)$. Thus $\log L(\sqrt n)$ dominates every fixed multiple of that correlation sum, as required there. Section~2 gives a direct proof to track the dependence on the multiplier. Matsui \cite[Corollaries~2.3 and 2.6]{mat} sharpens sufficient conditions for particular logarithmic and iterated logarithmic rates. Our converse concerns the entire $O(h)$ class. It leaves open what happens at a specified critical multiplier. For example, Matsui uses $\log_2$ and obtains sufficiency for $\rho(n)\le\alpha/\log_2 n$ eventually at logarithmic moment exponent $2\alpha$. Our assertion at $p=1$ allows the constant in the rate to increase with $u$. The two conclusions are consistent.

\subsection{Why a logarithm of the weight?}
Two blocks with correlation at most $r$ can change the variance per observation by a factor between $1-r$ and $1+r$ when joined. Successive doublings therefore allow factors exponential in $B$. A moment bound suppresses the second moment of the tail above $x$ by a factor $L(x)$. Taking logarithms compares the two effects. We first make this calculation uniform in all the truncations used to prove the CLT.

To realize exponential growth, let one rare event contribute at a random family of times. Grow the family by occasionally joining two smaller families with a long random gap. Its mean size multiplies by $1+p_j$ at level $j$. Across a cut, its left and right parts can communicate only through a join. The probability of the join matters linearly. A distance weight makes all join lengths except those near the distance to the cut geometrically cheap.

We prove the bound for one family, then pass to arbitrarily many independent families without increasing it.

\section{A common estimate for the sum and its tail}

The lower estimate concerns the original sequence, for which divergence of the variance is assumed. Related moment estimates extend even to certain symmetric functions of a block, as in Grin' \cite[Theorems~1--2]{gr24}. We work with sums throughout. We need the upper estimate also for the discarded tail, which changes with the sample size.

\begin{lemma}[Two estimates for block norms]\label{norm}
For $\rho=O(h)$ there are constants $C,c>0$ such that
\[
 \sigma_l\ge c\sqrt l\,e^{-C B(l)},\qquad
 \|S_l(Y)\|_2\le C\sqrt l\,e^{C B(l)}\|Y_0\|_2 . \tag{V}
\]
Here $l$ is large, and $Y_i$ is any centered square-integrable function of $X_i$. The constants are independent of the function.
\end{lemma}

\begin{proof}
Write $l=2b$ or $2b+1$. Take two blocks of length $b$, starting at $1$ and $b+k+1$. Allow the second to extend beyond $l$. For a centered process with one-site norm $u$ and sum norms $s_l$, the covariance bound across the gap gives
\[
 \sqrt{2(1-\rho(k))}\,s_b-2ku\le s_l
 \le\sqrt{2(1+\rho(k))}\,s_b+2ku.
\]
Indeed at most $2k$ terms have changed. First take $s=\sigma$ and fix $k$. Letting $b$ and then $k$ tend to infinity gives $\sigma_l/\sigma_b\to\sqrt2$. In particular $\sigma_l\ge c l^{2/5}$ by iteration down to a fixed range where all variances are positive.

Now take $k=\fl{b^{1/5}}$. For the lower estimate the relative error from the gap is $O(b^{-1/5})$. For the upper estimate divide by $\sqrt l\,u$ when $u>0$, so the additive error is $O(b^{-3/10})$. On successive halvings both powers sum to a bounded quantity, and the sum of the $\rho(k)$ is at most $C(1+B(l))$ since each dyadic range of $k$ occurs a bounded number of times. Multiplying the lower factors from a sufficiently large fixed starting range, using $1-z\ge e^{-2z}$ for $0\le z\le1/2$, and iterating the upper inequality proves (V).
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{main}]
We truncate at a small power of the final sample size and keep that cutoff while halving the block length. For a Rosenthal-type maximal inequality under $\rho$-mixing see Shao \cite{shao}. Here a fourth-moment recursion for the terminal sum suffices, provided its pure fourth-power coefficient stays strictly below four.

\lead{Truncate once, for all the blocks} At sample size $n$ center $X_i\1_{\{|X_i|\le n^{1/20}\}}$ to obtain $Y_i$, and put $T_l=S_l(Y)$. For every $l$ between a sufficiently large fixed $l_0$ and $n$,
\[
 \frac{\|S_l-T_l\|_2}{\sigma_l}
 \le C e^{2CB(n)}
 \left(\E X_0^2\1_{\{|X_0|>n^{1/20}\}}\right)^{1/2}=o(1).
\]
This is immediate for bounded $B$. Otherwise $B(n)\le C'B(n^{1/20})$ eventually by monotonicity, so $\log L/B\to\infty$ and the weighted moment give the last step. Thus $\|T_l\|_2\le2\sigma_l$ uniformly on this range. We also have $\E Y_0^4=O(n^{1/10})$.

\lead{A fourth moment from two halves} The useful feature of the fourth moment is the spare factor of two. Two pure fourth powers contribute a factor two, whereas the square of the variance grows by a factor four. This leaves room for fixed gaps and small mixed terms.

Let $P$ be conditional expectation onto the past minus expectation on variables in the future at lag $k$. For $Z$ in that future,
\[
 \|P Z\|_4\le 128^{1/4}\sqrt{\rho(k)}\,\|Z\|_4.
\]
Indeed the part with $|Z|\le t/4$ contributes at most $t/2$ pointwise, so
$\PP(|PZ|>t)\le4t^{-2}\rho(k)^2\E[Z^2\1_{\{|Z|>t/4\}}]$.
Integrate against $4t^3\dd t$. The reverse estimate holds by symmetry of maximal correlation.

Write $F_l=\E T_l^4$. For the centered sums $A,D$ of the two shifted blocks above, $|\E A^3D|\le128^{1/4}\sqrt{\rho(k)} F_b$, and likewise with the roles reversed. The quadratic product satisfies
\[
 \E A^2D^2\le(\E T_b^2)^2+\rho(k)F_b .
\]
Thus in $\E(A+D)^4$ the coefficient on $F_b$ is at most $2+8\cdot128^{1/4}\sqrt{\rho(k)}+6\rho(k)$. Use $|x+y|^4\le(1+\epsilon)|x|^4+C_\epsilon |y|^4$ to restore the changed terms. For small $\epsilon$ and large fixed $k$ this gives
\[
 F_l\le(9/4) F_b+C\sigma_b^4+C_k n^{1/10}.
\]
Divide by $\sigma_l^4$. Since $\sigma_l^4/\sigma_b^4\to4$, the coefficient of $F_b/\sigma_b^4$ is at most $2/3$ above a fixed cutoff. Iterate from $l=n$ down to that cutoff, keeping the truncation level fixed. The constant terms sum geometrically. Above $\sqrt n$ the $n^{1/10}/\sigma_l^4$ terms are bounded. All lower levels, including the fixed terminal range, together cost at most
$O(n^{1/10}(2/3)^{(\log_2 n)/2})=o(1)$.
Hence $F_n/\sigma_n^4$ stays bounded. The $L^2$ approximation proves uniform integrability of $(S_n/\sigma_n)^2$.

\lead{The limit} This is the uniform integrability criterion of Denker \cite{den}. We give the short argument here. For fixed $m$, split into $m$ blocks of length $b=\fl{n/m}$ and a bounded remainder. Delete a growing number $o(\min(b,\sigma_b))$ of terms at each start. The $L^2$ cost is $o(\sigma_b)$. The covariance bound gives $\sigma_n/\sigma_b\to\sqrt m$. Applied successively to the unit complex exponentials it also gives
\[
 \E e^{it S_n/\sigma_n}=
 \left(\E e^{it S_b/(\sqrt m\,\sigma_b)}\right)^m+o_n(1).
\]
For complex variables use real and imaginary parts. The inner expectation is $1-t^2/(2m)+o_m(1/m)$ uniformly for large $b$, by Taylor expansion on bounded standardized values and uniform integrability on the rest. Taking $n$ then $m$ to infinity proves the CLT. \end{proof}

\section{A family seen from a cut}
For the converse assume $B(x)\to\infty$. We build a random finite set and study how much its left fragment reveals about its right fragment. All joins must respect the prescribed rate even if it drops immediately after a single distance.

Put $L_j=16^j$. Start with a singleton $C_0=\{0\}$. At level $j$ keep one copy of $C_{j-1}$ with probability $1-p_j$, or take two independent copies with probability $p_j$. In the latter case place the first point of the right copy at distance $G_j$ from the last point of the left copy, uniformly among integers $L_j,\ldots,2L_j-1$. All choices are fresh. The leftmost point stays at zero. The diameter is less than $3L_j$ by induction. Set
\[
 p_j=\min\{1/4,\lambda h(3L_j)\},\qquad \lambda>0.
\]
Write $M_j=|C_j|$ and $m_j=\E M_j=\prod_{l\le j}(1+p_l)$. Then $m_j\to\infty$ by grouping the dyadic series in intervals of four and shifting by two places. Moreover $\E M_j^2\le2m_j^2$, by the recursion
\[
 \E M_j^2=(1+p_j)\E M_{j-1}^2+2p_jm_{j-1}^2.
\]

Fix a depth $b$. Sum the law of $z+C_b$ over all integer $z$ to form a translation-invariant measure $\nu$. Let $A,B$ be the restrictions of this random set to $(-\infty,0]$ and $[k,\infty)$. Give a nonempty fragment $D$ weight
\[
 w(D)=\left(\min_{u\in D}|u-k/2|\right)^{-1/2},\qquad w(\varnothing)=0 .
\]

\begin{lemma}[Two weighted estimates]\label{delete}
For nonempty $A$, and symmetrically for nonempty $B$, we have
\[
 \int_{\{A=a\}}w(B)\,\dd\nu
 \le C\lambda h(k)\,w(a)\nu(A=a).                      \tag{1}
\]
The measure of each such event is finite since every fixed site has mass $m_b$.
\end{lemma}
\begin{proof}
Mark a point of the left fragment. Its ancestors describe every possible connection to the right. This is the finite size-biased tree construction of the kind described by Lyons, Pemantle and Peres \cite[\S2]{spine}. Here the offspring law varies with the level, and the placement of the other child is part of the data. Figure~\ref{fig:delete} illustrates the deletion that lets us average over an unconditioned gap.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[dashed] (4.6,-.4)--(4.6,1.92) node[above] {$0$};
\draw[dashed] (6,-.4)--(6,1.92) node[above] {$k$};
\foreach \y in {0,1.4}{
 \draw[->](-.1,\y)--(11.2,\y);
 \foreach \x in {.25,.72,2.9,3.55,4.03} \fill (\x,\y) circle(.062);
}
\draw[<->](4.03,1.69)--(6.45,1.69) node[midway,above=3pt] {$G_j$};
\foreach \x in {6.45,7.05} \draw[fill=white](\x,1.4) circle(.082);
\foreach \x in {10.05,10.69} \fill (\x,1.4) circle(.062);
\foreach \x in {7.03,7.67} \fill (\x,0) circle(.062);
\draw[->] (10.05,1.2)--(7.03,.2);
\node[below] at (4.03,0) {$x$};
\node at (1.65,.64) {same left fragment};
\node at (9,-.42) {later attachment};
\end{tikzpicture}
\caption{Deleting the open points translates later right attachments. Their gaps are large enough to keep them to the right of zero, so the prescribed left fragment survives. Horizontal distances are schematic.}\label{fig:delete}
\end{figure}

\lead{Root the family at its last visible left point} For fixed $a$ put $x=\max a$, $d=k/2-x$. Under $\nu$ restricted to families containing $x$, normalize by $m_b$. One obtains the following independent choices along the ancestry of $x$. At level $j$ leave the current family alone, attach an independent sibling to its left, or attach one to its right, with probabilities
\[
 \frac{1-p_j}{1+p_j},\qquad\frac{p_j}{1+p_j},\qquad\frac{p_j}{1+p_j}.
\]
The gap has the original independent uniform law. Indeed summing over translations that hit $x$ is summing over the possible distinguished points. In a two-child family the distinguished point may be in either child, each contributing mass $m_{j-1}$, while the other child has its original law. Induction proves the description. In particular the product description is for the law conditioned only on $x$ being present. Conditioning also on the entire visible set would bias the free gap. We retain the indicator of that event inside the integral instead.

Only right siblings can contribute to $B$. A contributing sibling at level $j$ requires $k-x\le3L_j$. On this range deleting that sibling leaves the event $A=a$ unchanged whenever it held. Indeed all left attachments depend only on the left endpoint, so they stay fixed. Every higher right attachment still starts beyond zero since its gap is at least $16L_j>k-x$ and the remaining family contains $x$. Thus, fixing all other choices, we can charge a right attachment to the no-attachment choice at cost $p_j/(1-p_j)$, averaging its weight over the original free gap and sibling. More explicitly, if $\omega$ fixes all choices off the level-$j$ attachment, let $I_0(\omega)$ indicate $A=a$ after deletion. The contribution with a right sibling $D$ is at most
\[
 \frac{p_j}{1+p_j}\E_\omega\!\left[I_0(\omega)\E_{G_j,D}w(D_{\rm right})\right].
\]
Here $D_{\rm right}$ denotes the portion after placement in $[k,\infty)$. The no-attachment part of the probability of $A=a$ is $(1-p_j)\E I_0/(1+p_j)$. This is the source of the ratio. Equivalently one can draw independent potential gaps and siblings at every level, including levels with no attachment. A right sibling giving a nonzero charge is wholly invisible on the left because $x$ is already the last visible point. Removing it preserves the left endpoint. The left endpoints at all higher stages are then unchanged by induction. This explains why there is no factor for the number of possible later translations.

\lead{Why the random gap matters} For a fixed sibling shape, the expected weight it contributes is at most $C/\sqrt{L_j}$, uniformly in its position before the random translation. To see this, for $1\le u\le L_j$ choose $r$ with $16^r\le u<16^{r+1}$. The sibling is covered by at most $2^{j-1-r}$ intervals of length $3u$ from its level-$r$ subfamilies when $r<j$. Consequently the probability any translated point lies within $u$ of the midpoint is at most
\[
 C\,2^{j-1-r} u/L_j\le C'(u/L_j)^{3/4}.
\]
For $u=L_j$ the bound is trivial. Sum on shells $u/2<|z-k/2|\le u$ down to unit scale (include $1/2$ in the last shell), using that the distance for a point in $B$ is at least $1/2$. Distances larger than $L_j$ cost at most $L_j^{-1/2}$. The resulting series has exponent $3/4-1/2>0$, giving the claimed expectation.

The weight of a union is at most the sum of its weights. Thus the charge relative to $\nu(A=a)$ is at most
\[
 C\sum_{3L_j\ge k-x}p_j/\sqrt{L_j}
 \le C'\lambda h(k)/\sqrt{d}.
\]
This is (1). For the last comparison, the first eligible $L_j$ is at least $(k-x)/3\ge d/3$, subsequent inverse square roots decrease by a factor four, and $p_j\le\lambda h(3L_j)\le\lambda h(k)$ on the eligible set. Reflection about the midpoint preserves $\nu$ by symmetry of the two children and the sum over translations, so the other estimate follows.
\end{proof}

\section{From a single family to a stationary process}

We use the weighted row and column test of Schur \cite{schur}. The two estimates of Lemma~\ref{delete} concern uncentered fragment weights. Centering enters only when a fragment becomes the observation of a rare trial.

For any functions $f,g$ vanishing on the empty fragment, Cauchy--Schwarz with weights $w(B)/w(A)$ and its reciprocal on the event both sides are present gives
\[
 \left|\int f(A)g(B)\,\dd\nu\right|
 \le C\lambda h(k)\left(\int f(A)^2\,\dd\nu\int g(B)^2\,\dd\nu\right)^{1/2}.
 \tag{2}
\]
One can give the entire family an independent fair sign, recorded on each nonempty fragment. Apply (1) conditionally on the sign. Inequality (2) remains true.

The passage from a single family to its Poisson superposition is also a consequence of the pure-jump case of Chang and Chen \cite[Theorem~1.2]{cc}. Indeed, in two fixed observation windows, encode each nonempty fragment by a distinct nonzero real number on its side, and the empty fragment by zero. Push the intensity of pairs of fragments forward by this encoding, dropping the origin. The operator norm of the resulting jump measure in their theorem is bounded by (2). The two coordinate paths of a compound Poisson process up to time one reveal their respective lists of nonzero jumps, hence the corresponding superpositions. Jump times coincide only for the two coordinates of the same jump, almost surely. The work specific to this construction is the bound (1) before superposition. We include a direct proof of the passage by rare trials.

\begin{lemma}[Poisson superposition]\label{poisson}
At every integer start an independent Poisson number of families with mean $\theta$, all of depth $b$. Record the sum of their contributions at each site, each family contributing one at each of its points, or its common sign. This is stationary and has memory at most $3L_b$. Its maximal correlation at lag $k$ is bounded by $C\lambda h(k)$ \emph{independently} of $\theta$ and $b$.
\end{lemma}

\begin{proof}
We approximate the observations by a list of independent rare trials (for Poisson marking and superposition see \cite[Chs.~3 and 5]{poisson}) and use tensorization by Csáki and Fischer \cite{tensor}, see also \cite[Theorem~5.1(b)]{br}. For two finite observation sets retain the finite set of translates possibly hitting either of them. Approximate the Poisson sample by $N$ independent trials, each choosing any one such translate with probability $\theta/N$ per translate, and otherwise doing nothing. In a single trial subtract the value on an empty observation from each test. Extend these tests by restriction of $A,B$ to the observed coordinates. Their product and square expectations are precisely $\theta/N$ times the corresponding integrals in (2). The chance $p$ of activity is $O(1/N)$ at fixed observation sets and depth. Each squared mean is bounded by $p$ times its second moment, so the absolute correlation of the two trial observations is at most
\[
 (C\lambda h(k)+p)/(1-p).
\]

For independent pairs the maximal correlation of the two lists is bounded by the largest pair coefficient. Indeed for finitely many pairs, decompose each $L^2$ space into the orthogonal sums of products with centered factors on a specified subset and constants elsewhere. Different subsets are orthogonal across the two lists by independence. On matching subsets the conditional expectation matrix is a tensor product of the individual centered operators, so its norm is at most the product of their norms, by applying them one coordinate at a time. Simple product functions are dense, proving the assertion also for general variables. Countably many pairs follow by finite approximation.

Taking sums is a projection of the lists. The multinomial count formula gives independent Poisson counts in the limit for the finitely many possible translated shapes and signs. The convergence on this countable space is in total variation by truncating to a finite set of high limiting probability. Pass the covariance inequality first on bounded tests, then in $L^2$ and finally to the half-lines by finite-coordinate approximation. This proves the asserted mixing bound.
\end{proof}

\section{Making successive families dominate}

Our goal is to make a different layer dominate at each selected time. At one site the layers must instead have summable weighted second moments. For the rate-only assertion take $L\equiv1$. More generally suppose $\liminf\log L(x)/B(x)<\infty$. For infinitely many integers $b$ the ratio is bounded at $K_b=16^{4b}$. Indeed round $x$ down to $K_b$ and use monotonicity and $B(K_{b+1})/B(K_b)\to1$. The product for $m_b$ gives
\[
 \log m_b\ge c\lambda B(K_b)-O_{h,\lambda}(1)
\]
for an absolute $c>0$. To see this use $\log(1+p_j)\ge p_j/2$, omit the finite capped prefix and group the series up to $4b$ dyadic indices in fours, using $h(3L_j)\ge h(2^{4j+2})$. The series up to $16b$ is at most four times that up to $4b$. Hence we can choose $\lambda$ so that $L(K_b)\le m_b^{1/4}$ on an infinite set of depths. If the lower limit is zero this works for any $\lambda>0$, in particular $C\lambda\le\delta$.

Take independent layers and an independent i.i.d. fair sign sequence as a baseline. In layer $s$ take a selected depth $b=b_s$ and write
\[
 n_s=16^{2b},\quad M=M_b,\quad m=m_b,\quad D=3L_b,\qquad
 w_s=m^{-1/2},\quad a_s=\sqrt{n_s w_s/m}.
\]
Use Poisson rate $1/n_s$, with positive families at odd stages and signed ones at even stages. Center the result and multiply by $a_s$ to get a field $Y_s$. Its one-site variance is $w_s$. Indeed at one site the number of hits is Poisson of mean $m/n_s$ by splitting according to shapes and summing over possible starts.

For general $L$ cap $Y_s$ at $\pm n_s$ and center again to get $X_s$. Its one-site variance is at most $w_s$, since clipping decreases squared differences of two copies. It is bounded by $2n_s$. The $L^2$ cost at one site is at most
\[
 n_s^{-2}\|Y_{s,0}\|_6^3\le C\sqrt{w_s}/n_s .
\]
Indeed the count has sixth moment $O(m/n_s)$ since $m/n_s\le1$, and $a_s^6m/n_s=n_s^2w_s^3/m^2$. This small change lets $L$ have arbitrary jumps. Recentering is harmless in the displayed estimate. For a centered variable $Y$, the difference between $Y$ and its recentered clip is the centered version of the excess, whose $L^2$ norm is bounded by $\|Y\1_{\{|Y|>n_s\}}\|_2$.

Let $V_{s-1}$ bound the variance per observation of all earlier layers together with the baseline at all lengths. It is finite since the earlier layers have finite range of dependence. Choose depths increasing so fast that
\[
 w_s m\ge s^2 V_{s-1},\quad
 w_s\le 2^{-s}/n_{s-1}^2,\quad
 2^{2s+2}m^{-1/4}\le2^{-s},\quad 2^{s+2} n_s\le K_b
 \qquad(n_0=1).
\]
The output $X$ exists in $L^2$ and absolutely almost surely at each site. It is stationary with $\rho(k)\le C\lambda h(k)$ by the independent-pairs argument. Its variance at length $n$ is at least $n$ by the baseline. To check its moment use weights $c_s=2^{-s-1}$ including $s=0$ for the baseline. The magnitude of the sum is at most the largest $|X_{s,0}|/c_s$. This maximum exists almost surely since $\sum_s w_s/c_s^2<\infty$ by the chosen bounds. Thus by monotonicity, the desired expectation is at most the finite baseline term plus
\[
 \sum_{s\ge1} c_s^{-2}w_s L(K_{b_s})\le\sum_{s\ge1}2^{-s}.
\]

At $n_s$ divide by $a_s m=\sqrt{n_s w_s m}$. The earlier variance in these units is at most $1/s^2$. The later variance is at most $n_s^2\sum_{r>s}w_r/(a_s m)^2=o(1)$. Undoing the clipping in the current sum costs at most $C\sqrt{w_s}/(a_s m)=o(1)$ in $L^2$.

Replace the current sum by the complete contributions of the families starting at $1,\ldots,n_s$, centered. Only starts within $D$ of a boundary can cause a difference. A Poisson count has variance equal to its mean. Splitting by shape and sign, and bounding each difference by $M$ in units of $a_s$, gives a normalized error variance at most
\[
 \frac{2D}{n_s}\frac{\E M^2}{m^2}\le4D/n_s=o(1).
\]

\section{The two limits in closed form}
The replacement is exactly a centered compound Poisson sum of rate one with mark $M/m$, carrying a fair sign in the even layers. In fact the normalized family size always approaches a standard exponential. To see why, put $F_j(z)=\E z^{M_j}$ and $q_j=1-F_j(z)$ for $0<z<1$. The recursion $q_j=q_{j-1}(1+p_j F_{j-1}(z))$ gives
\[
 \frac{m_j}{q_j}-\frac{m_{j-1}}{q_{j-1}}
 =\frac{m_j-m_{j-1}}{1+p_j F_{j-1}(z)}.
\]
For fixed $t>0$, take $z=e^{-t/m_b}$, sum up to $b$ and divide by $m_b$. The initial term $1/(m_b(1-z))$ tends to $1/t$. The remaining terms sum to $1+o(1)$ because their denominators tend to one uniformly in $z$ as $j\to\infty$, and the weights $(m_j-m_{j-1})/m_b$ have total tending to one with negligible mass on each fixed prefix. Thus $F_b(e^{-t/m_b})\to1/(1+t)$, giving the exponential limit by uniqueness of Laplace transforms and tightness.

The second-moment recursion gives the same averaging mechanism. For $e_j=2-\E M_j^2/m_j^2$,
\[
 m_j e_j-m_{j-1}e_{j-1}=2(m_j-m_{j-1})p_j/(1+p_j).
\]
Hence $e_b\to0$, and the $L^2$ comparison gives $\sigma_{n_s}/(a_s m)\to\sqrt2$. Let $K$ be Poisson of mean one, $E_i$ standard exponentials and $R_i$ fair signs, all independent. Conditioning on the count, the limits of $S_{n_s}/\sigma_{n_s}$ on the odd and even layers are respectively
\[
 \frac{\sum_{i=1}^{K}E_i-1}{\sqrt2},\qquad
 \frac{\sum_{i=1}^{K}R_i E_i}{\sqrt2}.
\]
The first is bounded below and unbounded above, and the second unbounded on both sides. Up to the factor $\sqrt2$, the second law is the Poisson mixture of sums of Laplace variables in Bradley \cite[Theorem~3.3]{br25}. Bradley's process is a reversible Markov chain controlled in absolute regularity. Here the cut estimate controls maximal correlation at the prescribed lags. The point of changing the sign rule is that a change of scale and center preserves the number of unbounded ends of the support. One-sided escape of variance alone would not yield this obstruction.

A nondegenerate full affine limit would have to be an affine image of both. Indeed two disjoint bounded intervals at positive distance and of positive limiting mass bound the absolute slopes by tightness. Then translations are bounded, and a subsequential limiting slope cannot vanish. This is impossible given the supports. This proves Theorem~\ref{main}.

\section{Dependence on the rate constant}
The proof distinguishes a zero lower limit from a positive finite one. Here is the resulting quantitative qualification.

\begin{proposition}
Suppose $B(\infty)=\infty$. Let $R_*=\liminf\log L(x)/B(x)$. Define $d_*$ to be the infimum of the constants $d>0$ for which the standard scalar CLT can fail subject to $\rho(k)\le d h(k)$ for all $k$ and the stated moment assumption, using $\inf\varnothing=\infty$. Then
\[
                         c R_*\le d_*\le C R_*
\]
with absolute positive constants. The same estimates apply to the infimum for failure of every nondegenerate affine normalization.
\end{proposition}

\begin{proof}
For the lower bound, the exponent in (V) can be written as $C_0 d B(l)$ with $C_0$ absolute. Indeed each dyadic range in the halving argument occurs at most a fixed number of times, and the starting range and summable power errors contribute only to the outside constants. Thus the truncation argument works whenever $R_*$ exceeds a sufficiently large absolute multiple of $d$, since $B(n)\le 21 B(n^{1/20})$ eventually. For the upper bound use the depth selection in Section 5. The constant $c$ in the lower bound on $\log m_b$ is absolute, and rounding down does not increase the limiting ratio. It suffices to take $\lambda>4R_*/c$ in that construction. The factor converting $\lambda$ to the rate bound in (1)--(2) is also absolute, proving the assertion.
\end{proof}

\end{document}